\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalizing Disjoint-Set Union (Union--Find) in Lean~4: Strict Rank Invariants, Exponential Subtree Bounds, and Path Compression}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{UnionFind.lean}, namespace \texttt{UnionFind}, 2{,}090 lines, 85{,}850 bytes) of the disjoint-set union (union--find) data structure on finite domains $\mathrm{Fin}\,n$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we represent forests functionally as pairs $(\mathrm{parent}, \mathrm{rank})$ and adopt a strict rank-increase invariant along every non-self parent edge. From this single structural invariant we derive acyclicity (requiring no axioms at all), well-foundedness of the parent relation, total termination of \texttt{find}, \texttt{depth}, decidable reachability, and path compression without fuel, together with uniqueness and idempotence of \texttt{find}, an exact characterization of \texttt{find} via reachability to a root, and a full \texttt{Equivalence} specification for \texttt{sameSet}. We formulate both the root class-size invariant $2^{\mathrm{rank}(r)} \le |\mathrm{class}(r)|$ (\texttt{RootSizeInv}) and the stronger all-node subtree-size invariant $2^{\mathrm{rank}(x)} \le |\mathrm{subtree}(x)|$ (\texttt{SubtreeSizeInv}), proving that union by rank (\texttt{union}) preserves both invariants as well as the exact minimal equivalence-relation join specification, and that path compression (\texttt{findCompress}) preserves exact roots, equivalence classes, class sizes, strict rank increase, and \texttt{RootSizeInv} while ensuring compressed-path depth $\le 1$, global depth monotonicity, and idempotence. Consequently, every node satisfies $2^{\mathrm{rank}(x)} \le n$ and $\mathrm{depth}(x) + \mathrm{rank}(x) \le \mathrm{rank}(\mathrm{find}(x)) \le \lfloor \log_2 n \rfloor < \lfloor \log_2 n \rfloor + 1$. Finally, we machine-check both tightness---an explicit binomial-tree construction on $2^k$ vertices attaining $\mathrm{rank}(r) = k$ and $|\mathrm{class}(r)| = 2^k$---and sharpness via a concrete $\mathrm{Fin}\,4$ witness where path compression preserves \texttt{RootSizeInv} while breaking \texttt{SubtreeSizeInv} at a non-root node. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using no axioms at all).
\end{abstract}


\section{Introduction}
The disjoint-set union (union--find) data structure maintains a partition of a finite universe $\{0, \ldots, n - 1\}$ under two operations: querying the canonical representative of an element's equivalence class (\texttt{find}) and merging two classes (\texttt{union}) \cite{tarjan1975,tarjanvanleeuwen1984,clrs2022}. Representing each equivalence class as a rooted tree of parent pointers, the two classic heuristics---\emph{union by rank} and \emph{path compression}---combine simplicity of implementation with strong structural and complexity guarantees.

In a formal verification setting, union--find presents two well-known subtleties. First, defining \texttt{find} by recursion on parent pointers requires proving termination from an acyclicity or ranking invariant rather than resorting to artificial fuel arguments. Second, while pure union by rank maintains the exponential subtree-size bound $2^{\mathrm{rank}(x)} \le |\mathrm{subtree}(x)|$ at \emph{every} node~$x$, path compression can detach descendants from non-root internal nodes; consequently, only the root-level bound $2^{\mathrm{rank}(r)} \le |\mathrm{class}(r)|$ survives path compression, yet this still yields the full logarithmic rank and depth bounds for all nodes via monotonicity of rank along ancestor paths.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{UnionFind.lean}, namespace \texttt{UnionFind}, 2{,}090 lines, 85{,}850 bytes). Every definition, termination proof, invariant, logarithmic bound, tightness witness, and sharpness counterexample is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Functional Forests and Strict Rank Well-Foundedness}
\label{sec:forest}

To avoid any Mathlib dependency, Section~1 of \texttt{UnionFind.lean} establishes self-contained list-counting helpers (\texttt{countWhere}) over arbitrary types, including append additivity, monotonicity, congruence, disjoint-union additivity (\texttt{countWhere\_add\_disjoint}), positivity from membership, and \texttt{finRange\_add}, which decomposes $\mathrm{List.finRange}\,(a + b)$ into cast-left and shift-right blocks. We also define \texttt{maxFin} as the maximum value of a function $f : \mathrm{Fin}\,n \to \mathbb{N}$ (returning $0$ when $n = 0$), proving \texttt{le\_maxFin}: $f(x) \le \mathrm{maxFin}\,f$ for all $x \in \mathrm{Fin}\,n$. For base-2 logarithms, we define \texttt{log2Floor} by recursion on $\mathbb{N}$ and verify its exact agreement with core Lean's \texttt{Nat.log2} (\texttt{log2Floor\_eq\_natLog2}), yielding \texttt{le\_natLog2\_of\_two\_pow\_le}: $2^k \le n \Rightarrow k \le \mathrm{Nat.log2}\,n$.

\begin{definition}[Parent-Pointer Forest and Rank Invariant]
A \emph{union--find forest} on $\mathrm{Fin}\,n$ (\texttt{UF n}) consists of a parent map $\mathrm{parent} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ and a rank map $\mathrm{rank} : \mathrm{Fin}\,n \to \mathbb{N}$. A node $x$ is a \emph{root} (\texttt{isRoot uf x}) if $\mathrm{parent}(x) = x$. A forest satisfies the \emph{strict rank-increase invariant} (\texttt{RankStrict uf}) if
\[
\forall x \in \mathrm{Fin}\,n,\quad \mathrm{parent}(x) \ne x \implies \mathrm{rank}(x) < \mathrm{rank}(\mathrm{parent}(x)).
\]
The discrete initial forest \texttt{init n} sets $\mathrm{parent} = \mathrm{id}$ and $\mathrm{rank} \equiv 0$, satisfying \texttt{RankStrict (init n)} vacuously (\texttt{init\_rankStrict}).
\end{definition}

We define inductive reachability along zero or more non-self parent edges (\texttt{Reaches uf x y}) and along one or more non-self parent edges (\texttt{PosReaches uf x y}), and prove transitivity (\texttt{reaches\_trans}) and rank monotonicity (\texttt{reaches\_rank\_le}, \texttt{posReaches\_rank\_lt}).

\begin{theorem}[Acyclicity, Antisymmetry, and Well-Foundedness]
Let \texttt{hs : RankStrict uf}.
\begin{enumerate}
\item (\texttt{acyclic}) For every $x \in \mathrm{Fin}\,n$, $\neg\,\mathrm{PosReaches}\,\mathrm{uf}\,x\,x$. (This proof depends on no axioms at all.)
\item (\texttt{reaches\_antisymm}) If $\mathrm{Reaches}\,\mathrm{uf}\,x\,y$ and $\mathrm{Reaches}\,\mathrm{uf}\,y\,x$, then $x = y$.
\item (\texttt{parent\_wellFounded}) The non-trivial parent relation $\{(y, x) \mid \mathrm{parent}(x) \ne x \land y = \mathrm{parent}(x)\}$ is well-founded, via the measure $\mu(x) = \mathrm{maxFin}(\mathrm{rank}) - \mathrm{rank}(x)$.
\end{enumerate}
\end{theorem}

Importantly, the termination measure $\mu(x) = \mathrm{maxFin}(\mathrm{rank}) - \mathrm{rank}(x)$ requires no a priori upper bound on ranks in terms of~$n$; the sharp bound $\mathrm{rank}(x) \le \lfloor \log_2 n \rfloor$ is derived \emph{after} defining \texttt{find} and \texttt{classSize}.

\section{Representative Lookup, Depth, and Equivalence Classes}
\label{sec:find}

Using \texttt{termination\_by maxFin uf.rank - uf.rank x}, we define three fuel-free recursive functions for any forest \texttt{uf} with \texttt{h : RankStrict uf}:
\begin{itemize}
\item $\mathrm{find}\,\mathrm{uf}\,h\,x$: returns $x$ if $\mathrm{parent}(x) = x$, and recurses on $\mathrm{parent}(x)$ otherwise.
\item $\mathrm{depth}\,\mathrm{uf}\,h\,x$: returns $0$ if $\mathrm{parent}(x) = x$, and $1 + \mathrm{depth}\,\mathrm{uf}\,h\,(\mathrm{parent}(x))$ otherwise.
\item $\mathrm{reachesDec}\,\mathrm{uf}\,h\,x\,t$: Boolean reachability test returning \texttt{true} if $x = t$, \texttt{false} if $\mathrm{parent}(x) = x$, and recursing on $\mathrm{parent}(x)$ otherwise.
\end{itemize}
By proof irrelevance in Lean, \texttt{find} is independent of the choice of proof term $h$ (\texttt{find\_irrel}).

\begin{theorem}[Soundness of \texttt{find}, \texttt{depth}, and \texttt{reachesDec}]
For any \texttt{uf : UF n} with \texttt{h : RankStrict uf} and all $x, y, r, t \in \mathrm{Fin}\,n$:
\begin{enumerate}
\item (\texttt{find\_isRoot}, \texttt{find\_reaches}) $\mathrm{find}\,\mathrm{uf}\,h\,x$ is a root reachable from~$x$.
\item (\texttt{find\_unique\_root}, \texttt{find\_eq\_iff\_reaches\_root}) $\mathrm{find}\,\mathrm{uf}\,h\,x = r \iff \mathrm{Reaches}\,\mathrm{uf}\,x\,r \land \mathrm{isRoot}\,\mathrm{uf}\,r$.
\item (\texttt{find\_idempotent}) $\mathrm{find}\,\mathrm{uf}\,h\,(\mathrm{find}\,\mathrm{uf}\,h\,x) = \mathrm{find}\,\mathrm{uf}\,h\,x$.
\item (\texttt{depth\_add\_rank\_le\_find\_rank}, \texttt{depth\_le\_find\_rank}) $\mathrm{depth}\,\mathrm{uf}\,h\,x + \mathrm{rank}(x) \le \mathrm{rank}(\mathrm{find}\,\mathrm{uf}\,h\,x)$, and hence $\mathrm{depth}\,\mathrm{uf}\,h\,x \le \mathrm{rank}(\mathrm{find}\,\mathrm{uf}\,h\,x)$.
\item (\texttt{iterParent\_depth\_eq\_find}) Iterating $\mathrm{parent}$ exactly $\mathrm{depth}\,\mathrm{uf}\,h\,x$ times from $x$ yields $\mathrm{find}\,\mathrm{uf}\,h\,x$.
\item (\texttt{reachesDec\_iff\_reaches}) $\mathrm{reachesDec}\,\mathrm{uf}\,h\,x\,t = \mathrm{true} \iff \mathrm{Reaches}\,\mathrm{uf}\,x\,t$.
\end{enumerate}
\end{theorem}

Note that inequality~(4) gives the exact relationship between node depth and rank: because rank increases by at least~$1$ along every parent edge, the \emph{root's} rank bounds every descendant's depth, whereas a non-root node's own rank can be strictly smaller than its depth (indeed, every leaf has rank~$0$ regardless of its depth).

We define the induced relation $\mathrm{sameSet}\,\mathrm{uf}\,h\,x\,y \equiv (\mathrm{find}\,\mathrm{uf}\,h\,x = \mathrm{find}\,\mathrm{uf}\,h\,y)$ and prove that it is an equivalence relation (\texttt{sameSet\_equivalence : Equivalence (sameSet uf h)}), with \texttt{sameSet\_init\_iff} showing that \texttt{init n} induces equality. We define the class size and subtree size via \texttt{countWhere} over $\mathrm{List.finRange}\,n$:
\begin{align*}
\mathrm{classSize}\,\mathrm{uf}\,h\,r &= \bigl|\{x \in \mathrm{Fin}\,n \mid \mathrm{find}\,\mathrm{uf}\,h\,x = r\}\bigr|, \\
\mathrm{subtreeSize}\,\mathrm{uf}\,h\,x &= \bigl|\{y \in \mathrm{Fin}\,n \mid \mathrm{reachesDec}\,\mathrm{uf}\,h\,y\,x = \mathrm{true}\}\bigr|.
\end{align*}
For any root~$r$, $\mathrm{subtreeSize}\,\mathrm{uf}\,h\,r = \mathrm{classSize}\,\mathrm{uf}\,h\,r$ (\texttt{subtreeSize\_root\_eq\_classSize}), and distinct representatives have disjoint classes summing to at most~$n$ (\texttt{classSize\_add\_le\_n}).

\begin{definition}[Exponential Size Invariants]
For \texttt{uf : UF n} with \texttt{h : RankStrict uf}:
\begin{itemize}
\item \emph{Root size invariant} (\texttt{RootSizeInv uf h}): $\forall r,\; \mathrm{isRoot}\,\mathrm{uf}\,r \Rightarrow 2^{\mathrm{rank}(r)} \le \mathrm{classSize}\,\mathrm{uf}\,h\,r$.
\item \emph{Subtree size invariant} (\texttt{SubtreeSizeInv uf h}): $\forall x,\; 2^{\mathrm{rank}(x)} \le \mathrm{subtreeSize}\,\mathrm{uf}\,h\,x$.
\end{itemize}
\end{definition}

Clearly \texttt{SubtreeSizeInv} implies \texttt{RootSizeInv} (\texttt{subtreeSizeInv\_implies\_rootSizeInv}), and \texttt{init n} satisfies both because every class and subtree has size $1 = 2^0$ (\texttt{init\_subtreeSizeInv}, \texttt{init\_rootSizeInv}).

\begin{theorem}[Exponential Size and Logarithmic Rank/Depth Bounds]
\label{thm:logbounds}
If \texttt{RootSizeInv uf h} holds, then for every node $x \in \mathrm{Fin}\,n$:
\begin{align*}
2^{\mathrm{rank}(x)} &\le \mathrm{classSize}\,\mathrm{uf}\,h\,(\mathrm{find}\,\mathrm{uf}\,h\,x) \le n, \\
\mathrm{rank}(x) &\le \mathrm{Nat.log2}\,n < \mathrm{Nat.log2}\,n + 1, \\
2^{\mathrm{depth}\,\mathrm{uf}\,h\,x} &\le \mathrm{classSize}\,\mathrm{uf}\,h\,(\mathrm{find}\,\mathrm{uf}\,h\,x) \le n, \\
\mathrm{depth}\,\mathrm{uf}\,h\,x &\le \mathrm{Nat.log2}\,n < \mathrm{Nat.log2}\,n + 1.
\end{align*}
These correspond respectively to \texttt{two\_pow\_rank\_le\_classSize}, \texttt{two\_pow\_rank\_le\_n}, \texttt{rank\_le\_log2\_n}, \texttt{rank\_lt\_log2\_n\_succ}, \texttt{two\_pow\_depth\_le\_classSize}, \texttt{two\_pow\_depth\_le\_n}, \texttt{depth\_le\_log2\_n}, and \texttt{depth\_lt\_log2\_n\_succ}.
\end{theorem}
\begin{proof}
Since $\mathrm{rank}(x) \le \mathrm{rank}(\mathrm{find}\,\mathrm{uf}\,h\,x)$ and $\mathrm{depth}\,\mathrm{uf}\,h\,x \le \mathrm{rank}(\mathrm{find}\,\mathrm{uf}\,h\,x)$, monotonicity of $k \mapsto 2^k$ combined with \texttt{RootSizeInv} at the root $\mathrm{find}\,\mathrm{uf}\,h\,x$ yields the exponential lower bounds. The upper bound $\mathrm{classSize} \le n$ holds because $|\mathrm{List.finRange}\,n| = n$, and applying \texttt{le\_natLog2\_of\_two\_pow\_le} yields the logarithmic bounds (which also imply $\mathrm{rank}(x) < n$ via $k < 2^k$).
\end{proof}

\section{Union by Rank}
\label{sec:union}

Given two roots $r_1, r_2 \in \mathrm{Fin}\,n$, \texttt{linkRoots uf r1 r2} returns \texttt{uf} if $r_1 = r_2$; attaches $r_1$ under $r_2$ without changing ranks (\texttt{setParent}) if $\mathrm{rank}(r_1) < \mathrm{rank}(r_2)$; symmetrically attaches $r_2$ under $r_1$ if $\mathrm{rank}(r_2) < \mathrm{rank}(r_1)$; and attaches $r_1$ under $r_2$ while incrementing $\mathrm{rank}(r_2)$ by~$1$ (\texttt{setParentBumpRank}) when $\mathrm{rank}(r_1) = \mathrm{rank}(r_2)$. We define
\[
\mathrm{union}\,\mathrm{uf}\,h\,x\,y = \mathrm{linkRoots}\,\mathrm{uf}\,(\mathrm{find}\,\mathrm{uf}\,h\,x)\,(\mathrm{find}\,\mathrm{uf}\,h\,y).
\]

To avoid duplicating proofs across the three non-trivial linking branches, we isolate a private specification record \texttt{LinkSpec uf uf' a b} asserting that $a, b$ are distinct roots of \texttt{uf} and that \texttt{uf'.parent} agrees with \texttt{uf.parent} everywhere except mapping $a \mapsto b$. From \texttt{LinkSpec} alone we prove:
\begin{itemize}
\item Exact root characterization: $\mathrm{isRoot}\,\mathrm{uf}'\,x \iff \mathrm{isRoot}\,\mathrm{uf}\,x \land x \ne a$.
\item Exact reachability: $\mathrm{Reaches}\,\mathrm{uf}'\,z\,w \iff \mathrm{Reaches}\,\mathrm{uf}\,z\,w \lor (\mathrm{Reaches}\,\mathrm{uf}\,z\,a \land w = b)$.
\item Exact representative update: $\mathrm{find}\,\mathrm{uf}'\,h'\,z = b$ if $\mathrm{find}\,\mathrm{uf}\,h\,z = a$, and $\mathrm{find}\,\mathrm{uf}\,h\,z$ otherwise.
\item Exact class and subtree sizes: both $\mathrm{classSize}$ and $\mathrm{subtreeSize}$ at $b$ become the sum of the old sizes at $a$ and $b$, while all other classes ($r \notin \{a, b\}$) and all other subtrees ($w \ne b$) are strictly unchanged.
\end{itemize}

\begin{theorem}[Correctness and Invariant Preservation of \texttt{union}]
Let \texttt{uf : UF n}, \texttt{h : RankStrict uf}, and $x, y, a, b \in \mathrm{Fin}\,n$, and write $\mathrm{uf}' = \mathrm{union}\,\mathrm{uf}\,h\,x\,y$.
\begin{enumerate}
\item (\texttt{union\_rankStrict}) $\mathrm{uf}'$ satisfies \texttt{RankStrict} (hence acyclicity and well-foundedness).
\item (\texttt{union\_rootSizeInv}, \texttt{union\_subtreeSizeInv}) If \texttt{uf} satisfies \texttt{RootSizeInv} (resp.\ \texttt{SubtreeSizeInv}), then so does $\mathrm{uf}'$. In particular, in the equal-rank case $\mathrm{rank}(a) = \mathrm{rank}(b) = k$, the merged root's class and subtree sizes satisfy
\[
2^{k+1} = 2^k + 2^k \le |\mathrm{class}(a)| + |\mathrm{class}(b)| = |\mathrm{class}'(b)|.
\]
\item (\texttt{sameSet\_union\_iff}) Letting $h'$ be the induced \texttt{RankStrict} proof,
\begin{align*}
\mathrm{sameSet}\,\mathrm{uf}'\,h'\,a\,b \iff\;& \mathrm{sameSet}\,\mathrm{uf}\,h\,a\,b \\
&\lor (\mathrm{sameSet}\,\mathrm{uf}\,h\,a\,x \land \mathrm{sameSet}\,\mathrm{uf}\,h\,b\,y) \\
&\lor (\mathrm{sameSet}\,\mathrm{uf}\,h\,a\,y \land \mathrm{sameSet}\,\mathrm{uf}\,h\,b\,x).
\end{align*}
\item (\texttt{union\_minimal\_equiv}) For any equivalence relation $R$ on $\mathrm{Fin}\,n$ containing $\mathrm{sameSet}\,\mathrm{uf}\,h$ with $R(x, y)$, we have $\mathrm{sameSet}\,\mathrm{uf}'\,h'\,a\,b \Rightarrow R(a, b)$.
\end{enumerate}
\end{theorem}

Immediate corollaries (\texttt{union\_classSize\_rank\_bound}, \texttt{union\_rank\_le\_log2\_n}, \texttt{union\_depth\_le\_log2\_n}) transfer Theorem~\ref{thm:logbounds} directly to the forest produced by \texttt{union}.

\section{Path Compression and Bundled \texttt{ValidUF} Interface}
\label{sec:compress}

Given a target root $r$ and a starting node $x$, we define \texttt{compressTo uf h r x} recursively (again using $\mathrm{maxFin}(\mathrm{rank}) - \mathrm{rank}(x)$): if $\mathrm{parent}(x) = x$, return \texttt{uf}; otherwise compress from $\mathrm{parent}(x)$ and set $x$'s parent directly to~$r$. Full path compression is then
\[
\mathrm{findCompress}\,\mathrm{uf}\,h\,x = (\mathrm{find}\,\mathrm{uf}\,h\,x,\; \mathrm{compressTo}\,\mathrm{uf}\,h\,(\mathrm{find}\,\mathrm{uf}\,h\,x)\,x).
\]
We also define \texttt{unionCompress}, which runs \texttt{findCompress} on both operands before invoking \texttt{linkRoots}.

By induction along \texttt{compressTo}, ranks are completely unchanged (\texttt{compressTo\_rank}), every root remains a root (\texttt{compressTo\_parent\_of\_root}), every non-root node reachable from $x$ has its parent redirected directly to $r$ (\texttt{compressTo\_parent\_of\_reaches}), and every node not reachable from $x$ keeps its exact original parent (\texttt{compressTo\_parent\_of\_not\_reaches}). These three lemmas require no classical decidability of \texttt{Reaches} and drive the entire verification of path compression:

\begin{theorem}[Correctness of Path Compression]
Let \texttt{uf : UF n}, \texttt{h : RankStrict uf}, and $x, y, a, b \in \mathrm{Fin}\,n$, and write $(r, \mathrm{uf}_1) = \mathrm{findCompress}\,\mathrm{uf}\,h\,x$.
\begin{enumerate}
\item (\texttt{findCompress\_rankStrict}) $\mathrm{uf}_1$ satisfies \texttt{RankStrict} (since any redirected non-root $y$ satisfies $\mathrm{rank}(y) < \mathrm{rank}(\mathrm{find}\,\mathrm{uf}\,h\,y) = \mathrm{rank}(r)$).
\item (\texttt{findCompress\_find\_eq}, \texttt{findCompress\_sameSet\_iff}) For all $y$, $\mathrm{find}\,\mathrm{uf}_1\,h_1\,y = \mathrm{find}\,\mathrm{uf}\,h\,y$, and hence \texttt{sameSet} and every \texttt{classSize} are exactly preserved.
\item (\texttt{findCompress\_rootSizeInv}) If \texttt{RootSizeInv uf h} holds, then \texttt{RootSizeInv uf\_1 h\_1} holds (preserving all logarithmic bounds of Theorem~\ref{thm:logbounds}).
\item (\texttt{findCompress\_depth\_of\_reaches\_le\_one}) Every node $y$ reachable from $x$ satisfies $\mathrm{depth}\,\mathrm{uf}_1\,h_1\,y \le 1$.
\item (\texttt{findCompress\_depth\_le}) For every node $y \in \mathrm{Fin}\,n$ (on or off the compressed path), $\mathrm{depth}\,\mathrm{uf}_1\,h_1\,y \le \mathrm{depth}\,\mathrm{uf}\,h\,y$.
\item (\texttt{findCompress\_idempotent}) Applying \texttt{findCompress} a second time to $x$ returns the exact same forest $\mathrm{uf}_1$.
\end{enumerate}
\end{theorem}

The companion theorems \texttt{unionCompress\_rankStrict}, \texttt{unionCompress\_rootSizeInv}, and \texttt{unionCompress\_sameSet\_iff} verify that combining path compression with union by rank preserves all invariants and satisfies the exact same equivalence-relation join specification. Section~7 of \texttt{UnionFind.lean} packages $(\mathrm{uf}, \mathrm{rankStrict}, \mathrm{rootSize})$ into a bundled structure \texttt{ValidUF n} exposing \texttt{empty}, \texttt{find}, \texttt{depth}, \texttt{sameSet}, \texttt{union}, \texttt{findCompress}, and \texttt{unionCompress}.

\section{Tightness and Sharpness Witnesses}
\label{sec:witnesses}

To confirm that our bounds and invariant choices are tight and non-vacuous, Sections~8 and~9 of \texttt{UnionFind.lean} machine-check two structural witnesses.

\begin{theorem}[Tightness of Exponential Lower Bound (\texttt{exists\_tight\_binomial\_uf})]
For every $k \in \mathbb{N}$, there exist a valid forest $v : \mathrm{ValidUF}\,(2^k)$ and a root $r \in \mathrm{Fin}\,(2^k)$ such that
\[
\mathrm{isRoot}\,v.\mathrm{uf}\,r,\qquad v.\mathrm{uf.rank}\,r = k,\qquad \text{and}\qquad \mathrm{classSize}\,v.\mathrm{uf}\,v.\mathrm{rankStrict}\,r = 2^k.
\]
\end{theorem}
\begin{proof}
By induction on~$k$. For $k = 0$, \texttt{ValidUF.empty 1} has root $0$ of rank $0$ and class size $1 = 2^0$. Given a witness on $m = 2^k$ vertices, we form the disjoint sum \texttt{doubleUF v.uf} on $m + m$ vertices (proving preservation of \texttt{RankStrict}, \texttt{find}, \texttt{classSize}, and \texttt{RootSizeInv} on both halves via \texttt{finRange\_add}) and link the two equal-rank roots $\mathrm{castAdd}\,m\,r$ and $\mathrm{natAdd}\,m\,r$ with \texttt{setParentBumpRank}. The resulting root has rank $k + 1$ and class size $2^k + 2^k = 2^{k+1}$; transporting along $2^k + 2^k = 2^{k+1}$ completes the induction.
\end{proof}

\begin{theorem}[Sharpness of \texttt{RootSizeInv} under Path Compression]
(\texttt{path\_compression\_breaks\_nonroot\_subtreeSizeInv}) There exist a forest $\mathrm{uf} : \mathrm{UF}\,4$ and \texttt{h : RankStrict uf} such that \texttt{SubtreeSizeInv uf h} holds, and after calling \texttt{findCompress} on node~$0$:
\begin{enumerate}
\item \texttt{RootSizeInv} still holds (root~$3$ keeps rank~$2$ and class size $4 = 2^2$), and
\item \texttt{SubtreeSizeInv} fails at non-root node~$1$ (which keeps rank~$1$ while its subtree size drops from $2$ to $1 < 2^1$).
\end{enumerate}
\end{theorem}

The witness models the forest produced by \texttt{union(0,1)}, \texttt{union(2,3)}, and \texttt{union(1,3)}, where node~$0$ points to~$1$ and nodes~$1, 2$ point to root~$3$, with ranks $(0, 1, 0, 2)$. Compressing the path from $0$ redirects $0$'s parent straight to root~$3$, leaving node~$1$ as a rank-$1$ leaf with subtree $\{1\}$. All checks are carried out by kernel reduction and rewriting, without \texttt{native\_decide}.

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{UnionFind.lean} (2{,}090 lines, 85{,}850 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 29 depend on \texttt{[propext, Classical.choice, Quot.sound]} and 1 (\texttt{acyclic}) depends on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
No non-trivial cycles & \texttt{acyclic} & (none) \\
Parent well-foundedness & \texttt{parent\_wellFounded} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{find} returns a root & \texttt{find\_isRoot} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness of root & \texttt{find\_unique\_root} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{find} characterization & \texttt{find\_eq\_iff\_reaches\_root} & \texttt{propext, Classical.choice, Quot.sound} \\
Idempotence of \texttt{find} & \texttt{find\_idempotent} & \texttt{propext, Classical.choice, Quot.sound} \\
Depth + rank bound & \texttt{depth\_add\_rank\_le\_find\_rank} & \texttt{propext, Classical.choice, Quot.sound} \\
Iterated parent to root & \texttt{iterParent\_depth\_eq\_find} & \texttt{propext, Classical.choice, Quot.sound} \\
Decidable reachability & \texttt{reachesDec\_iff\_reaches} & \texttt{propext, Classical.choice, Quot.sound} \\
Equivalence spec. & \texttt{sameSet\_equivalence} & \texttt{propext, Classical.choice, Quot.sound} \\
Root subtree = class & \texttt{subtreeSize\_root\_eq\_classSize} & \texttt{propext, Classical.choice, Quot.sound} \\
Disjoint class sizes & \texttt{classSize\_add\_le\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Exp.\ size vs.\ class & \texttt{two\_pow\_rank\_le\_classSize} & \texttt{propext, Classical.choice, Quot.sound} \\
Exp.\ rank bound & \texttt{two\_pow\_rank\_le\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Log rank bound & \texttt{rank\_le\_log2\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict $\log_2 n + 1$ & \texttt{rank\_lt\_log2\_n\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Log depth bound & \texttt{depth\_le\_log2\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{union} strict rank & \texttt{union\_rankStrict} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{union} root size & \texttt{union\_rootSizeInv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{union} subtree size & \texttt{union\_subtreeSizeInv} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact \texttt{union} join & \texttt{sameSet\_union\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{union} universality & \texttt{union\_minimal\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Compress strict rank & \texttt{findCompress\_rankStrict} & \texttt{propext, Classical.choice, Quot.sound} \\
Compress preserves \texttt{find} & \texttt{findCompress\_find\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Compress root size & \texttt{findCompress\_rootSizeInv} & \texttt{propext, Classical.choice, Quot.sound} \\
Path depth $\le 1$ & \texttt{findCompress\_depth\_of\_reaches\_le\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Depth monotonicity & \texttt{findCompress\_depth\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Compress idempotence & \texttt{findCompress\_idempotent} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial tightness & \texttt{exists\_tight\_binomial\_uf} & \texttt{propext, Classical.choice, Quot.sound} \\
Subtree sharpness & \texttt{path\_compression\_breaks\_nonroot\_subtreeSizeInv} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{UnionFind.lean} (namespace \texttt{UnionFind}; verbatim transcript in \texttt{anc/verification.log}). Totals: 29 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}